\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Fb}{\overline{\mathbb{F}}_q}
\title{$L$-functions of affine equations: rationality and a Lefschetz trace formula}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID 0009-0009-1526-1178}
\date{November 22, 2026}
\begin{document}
\begin{abstract}
Grishkov and Logachev attached to an affine equation $PX=0$, $P\in\F_{q^d}[T,\tau]$, the characteristic polynomial of
Frobenius on its space of solutions in $\Fb[[T]]$, showed that its coefficients are algebraic over $\F_q(T)$, and asked
for an analogue, for affine equations, of the Lefschetz trace formula for $L$-functions of $t$-motives, and whether the
global $L$-function lies in $\overline{\F_q(T,U)}\cap\F_q[T][[U]]$. We show that the coefficients are in fact rational,
with explicit denominators; that when the top coefficient of $P$ in $\tau$ does not involve $T$, the global $L$-function
is the $L$-function of a free $\tau$-sheaf, so that the trace formula of B\"ockle--Pink applies and
$L(P,U)\in\F_q[T](U)\cap\F_q[T][[U]]$; and that without this condition the answer is negative: for
$P=(1+\theta T)\tau+1$ we compute $L(P,U)=\sum_dT^{q+\dots+q^d-d}U^d/\prod_{i\le d}(1-T^{q^i-1})$, the generating series
of the coefficients of the Carlitz logarithm, whose coefficients are not in $\F_q[T]$ and which is transcendental over
$\F_q(T,U)$.
\end{abstract}
\maketitle

\section{The problem}
Let $A=\F_q[\theta]$. Following \cite[(1.5), \S1A]{GL23}, write an affine equation as $PX=0$ with
\[
P=\sum_{\gamma=0}^{r_0}p_\gamma(T)\,\tau^\gamma,\qquad p_\gamma(T)=a_\gamma+\sum_{\beta\ge1}b_{\beta\gamma}T^\beta ,
\]
where $\tau a=a^q\tau$ on coefficients, $T$ is central, and $\tau(\sum x_iT^i)=\sum x_i^qT^i$. We always assume
$a_0a_{r_0}\neq0$ (the head of $P$ has both extreme coefficients), so that $p_0(T)$ and $p_{r_0}(T)$ are units of the
power series ring. For $P\in\F_{q^d}[T,\tau]$, the solutions of $PX=0$ in $\Fb[[T]]$ form an $\F_q[[T]]$-module $V(P)$
of rank $r_0$, on which $Fr=\tau^d$ acts; Grishkov and Logachev showed that the coefficients of
$Ch(P)=\det(Fr-U\cdot\mathrm{Id})$ are algebraic over $\F_q(T)$ \cite[Thm.~1A.1]{GL23}. They recalled the trace formula
\[
L(\mathcal E,\tau,U)=\frac{\det(1-H^1(\mathbb P^1,\tau\circ\varphi)\,U)}{\det(1-H^0(\mathbb P^1,\tau\circ\varphi)\,U)}
\]
for the $L$-functions of $t$-motives, which implies $L\in\F_q[t](U)\cap\F_q[t][[U]]$, and asked to formulate and prove
an analogue for affine equations, and whether $L(P,U)\in\overline{\F_q(t,U)}\cap\F_q[t][[U]]$ \cite[\S1A]{GL23}.

\section{Local factors are rational}
Let $P\in\F_{q^d}[T,\tau]$ with $a_0a_{r_0}\ne0$. Let $C\in GL_{r_0}(\F_{q^d}[[T]])$ be the companion matrix with ones
above the diagonal and last row $(-p_0/p_{r_0},\dots,-p_{r_0-1}/p_{r_0})$; its entries lie in
$\F_{q^d}[T][1/p_{r_0}]$, and $\det C=\pm p_0/p_{r_0}$. For a matrix $B$ write $B^{(i)}$ for $B$ with the $q^i$-power
applied to the coefficients of its entries (not to $T$), and $C^{[d]}=C^{(d-1)}\cdots C^{(1)}C$.

\begin{lemma}\label{lem:lang}
The map $X\mapsto Y=(X,\tau X,\dots,\tau^{r_0-1}X)$ identifies $V(P)$ with $W=\{Y\in\Fb[[T]]^{r_0}:\tau Y=CY\}$. The
$\F_q[[T]]$-module $W$ is free of rank $r_0$, and a basis of $W$, written as the columns of a matrix $B$, satisfies
$B\in GL_{r_0}(\Fb[[T]])$.
\end{lemma}

\begin{proof}
$PX=0$ says $\tau^{r_0}X=-p_{r_0}^{-1}\sum_{\gamma<r_0}p_\gamma\tau^\gamma X$, which is the last row of $\tau Y=CY$; the
other rows are tautological. Write $C=C_0+TC_1+\cdots$ with $C_0\in GL_{r_0}(\F_{q^d})$. Modulo $T$, the solutions of
$\tau y=C_0y$ in $\Fb^{r_0}$ form an $\F_q$-space of dimension $r_0$ spanning $\Fb^{r_0}$ (Lang's theorem). If $Y$ is
known modulo $T^m$, the next coefficient $y_m$ must satisfy $y_m^{(1)}-C_0y_m=c$ for a known $c$, and the map
$y\mapsto y^{(1)}-C_0y$ of $\Fb^{r_0}$ is surjective (it is a finite \'etale isogeny of $\mathbb G_a^{r_0}$). Hence every
solution modulo $T$ lifts, $W\to W\bmod T$ is onto, and lifts of a basis modulo $T$ give a basis $B$ of $W$ with
$B\bmod T$ invertible.
\end{proof}

\begin{theorem}\label{thm:local}
$Ch(P)=\det(C^{[d]}-U\cdot\mathrm{Id})$. Its coefficients lie in $\F_q(T)\cap\F_q[[T]]$; more precisely the coefficient
of $U^{r_0-k}$ lies in $N(p_{r_0})^{-k}\F_q[T]$, where $N(p_{r_0})=\prod_{i<d}p_{r_0}^{(i)}\in\F_q[T]$. In particular all
coefficients are polynomials if $p_{r_0}$ is a constant.
\end{theorem}

\begin{proof}
$\tau^dY=C^{[d]}Y$ for $Y\in W$, since $\tau(CY)=C^{(1)}\tau Y$. With $B$ as in Lemma \ref{lem:lang}, $\tau^dB=BF$ where
$F$ is the matrix of $Fr$ on $W$, with entries in $\F_q[[T]]$; so $F=B^{-1}C^{[d]}B$ and the characteristic polynomials
agree. Its coefficients lie in $\F_q[[T]]$ and in $\F_{q^d}(T)$; an element of $\F_{q^d}(T)$ whose expansion has
coefficients in $\F_q$ is fixed by the Frobenius of $\F_{q^d}(T)/\F_q(T)$, hence lies in $\F_q(T)$. Each $C^{(i)}$ has
entries in $p_{r_0}^{(i)-1}\F_{q^d}[T]$, so $C^{[d]}$ has entries in $N(p_{r_0})^{-1}\F_{q^d}[T]$ and its $k\times k$
minors in $N(p_{r_0})^{-k}\F_{q^d}[T]$; and $N(p_{r_0})\in\F_q[T]$ since it is Frobenius invariant.
\end{proof}

This sharpens \cite[Thm.~1A.1]{GL23} from algebraic to rational, and gives the denominators.

\section{The global $L$-function}
Now let $P\in A[T,\tau]$, with $a_0a_{r_0}\neq0$ in $A$, and let $X=\mathrm{Spec}\,A[1/a_0a_{r_0}]$. For a closed point
$\mathfrak p$ of $X$, of degree $d$, let $P_{\mathfrak p}\in\F_{q^d}[T,\tau]$ be the reduction of $P$; its head has
nonzero extreme coefficients, and $V(P_{\mathfrak p})$, $Fr_{\mathfrak p}=\tau^d$ are as above. Following the
convention $L(M,U)=\det(I_r-Q^{[d]}U^d)^{-1}$ of \cite[\S1A]{GL23} for $t$-motives, we define
\[
L(P,U)=\prod_{\mathfrak p\in|X|}\det\bigl(1-Fr_{\mathfrak p}\,U^{\deg\mathfrak p}\mid V(P_{\mathfrak p})\bigr)^{-1}
=\prod_{\mathfrak p}\det\bigl(1-C_{\mathfrak p}^{[\deg\mathfrak p]}U^{\deg\mathfrak p}\bigr)^{-1}
\in1+U\,\F_q[[T]][[U]],
\]
the product converging $U$-adically (there are finitely many $\mathfrak p$ of each degree), the second expression by
Theorem \ref{thm:local}.

\begin{theorem}\label{thm:global}
Assume that $p_{r_0}=a_{r_0}$ does not involve $T$ (no tail monomial of $\tau$-degree $r_0$). Let $\mathcal F_P$ be the
free coherent $\tau$-sheaf on $X$ with coefficients in $\F_q[T]$, of rank $r_0$, with $\tau$ given by the companion
matrix $C\in M_{r_0}(A[1/a_{r_0}][T])$. Then $L(P,U)=L(X,\mathcal F_P,U)$, and
\[
L(P,U)=\prod_i\det\bigl(1-U\tau\mid H^i_c(X,\mathcal F_P)\bigr)^{(-1)^{i+1}}\in\F_q[T](U)\cap\F_q[T][[U]],
\]
where $H^i_c$ is the cohomology with compact supports of the crystal attached to $\mathcal F_P$ \cite{BP09}. This is
an analogue of the trace formula recalled above, and answers the question of \cite[\S1A]{GL23} positively for these
$P$, with a rational (not only algebraic) function.
\end{theorem}

\begin{proof}
At a closed point $x=\mathfrak p$ of degree $d$, the fibre of $\mathcal F_P$ is $(\F_{q^d}[T])^{r_0}$ with $\tau$ acting
by $C_{\mathfrak p}$, semilinearly in $\F_{q^d}$; its local factor $\det_{\F_q[T]}(1-U\tau\mid\mathcal F_{P,x})^{-1}$
equals $\det_{\F_{q^d}[T]}(1-U^d\tau^d\mid\mathcal F_{P,x})^{-1}=\det(1-C_{\mathfrak p}^{[d]}U^d)^{-1}$ (the usual
reduction for semilinear maps, see \cite{TW96}, \cite[\S8]{Boe12}). So $L(P,U)$ is the $L$-function of $\mathcal F_P$.
The coefficient ring $\F_q[T]$ is regular and reduced, hence a good coefficient ring, and the trace formula of
B\"ockle--Pink \cite{BP09}, \cite[Thm.~4.3, Thm.~8.14, Cor.~8.15]{Boe12} gives the displayed formula, whose factors
are polynomials in $1+U\F_q[T][U]$ or their inverses. Rationality was first proved by Taguchi and Wan \cite{TW96}.
\end{proof}

\begin{proposition}\label{prop:counter}
Let $P=(1+\theta T)\tau+1$, so $r_0=1$, $a_0=a_1=1$ and every $\mathfrak p$ is good. Then the coefficient of $U$ in
$L(P,U)$ is $T^{q-1}/(1-T^{q-1})$, which is not in $\F_q[T]$. Hence $L(P,U)\notin\F_q[T][[U]]$, and the question of
\cite[\S1A]{GL23} has a negative answer without the assumption of Theorem \ref{thm:global}.
\end{proposition}

\begin{proof}
Only the $\mathfrak p=\theta-c$, $c\in\F_q$, contribute to $U^1$. There $C_{\mathfrak p}=-1/(1+cT)$ and the local
factor is $(1+U/(1+cT))^{-1}=1-U/(1+cT)+\cdots$. With $y=1/T$,
\[
\sum_{c\in\F_q}\frac1{1+cT}=\frac1T\sum_{c}\frac1{y+c}=\frac1T\cdot\frac{-1}{y^q-y}=-\frac{T^{q-1}}{1-T^{q-1}},
\]
using $\sum_c1/(y-c)=(y^q-y)'/(y^q-y)$. So the coefficient of $U$ is $T^{q-1}/(1-T^{q-1})$.
\end{proof}

\section{The general case: an explicit transcendental $L$-function}
\begin{lemma}\label{lem:eis}
Let $R$ be an integrally closed domain of characteristic $p$ with fraction field $K$, and let $f=\sum_nc_nU^n\in K[[U]]$
be algebraic over $K(U)$. Then there is $0\ne a\in R$ with $c_n\in R[1/a]$ for all $n$.
\end{lemma}

\begin{proof}
Let $K'$ be the perfect closure of $K$ and $R'=\{x\in K':x^{p^k}\in R\text{ for some }k\}$. The powers $f^{p^i}$,
$0\le i\le m$, are linearly dependent over $K'(U)$ for some $m$: $\sum_{i\ge i_0}A_if^{p^i}=0$ with $A_i\in K'[U]$,
$A_{i_0}\ne0$. If $i_0>0$, write $A_i=\sum_{j<p}U^jB_{ij}^p$ with $B_{ij}\in K'[U]$ ($K'$ is perfect); as
$1,U,\dots,U^{p-1}$ are linearly independent over $K'((U^p))$, each $\sum_iB_{ij}^pf^{p^i}$ vanishes, hence
$\sum_iB_{ij}f^{p^{i-1}}=0$, and some $B_{i_0j}\ne0$. So we may assume $i_0=0$. Write $A_i=\sum_ja_{ij}U^j$ and
$A_0=U^s(b+\cdots)$, $b\ne0$. The coefficient of $U^{N+s}$ in $\sum_iA_if^{p^i}$ is
\[
b\,c_N+\sum_{k\ge1}a_{0,s+k}c_{N-k}+\sum_{i\ge1}\ \sum_{j+np^i=N+s}a_{ij}c_n^{p^i}=0,
\]
and in the last sum $n\le(N+s)/p<N$ as soon as $N>s/(p-1)$. By induction all $c_N$ lie in the ring generated over $R'$
by $1/b$, the $a_{ij}$ and finitely many $c_n$, which is contained in $R'[1/a']$ for some $0\neq a'\in R'$; replacing
$a'$ by a $p$-power we may take $a'=a\in R$. If $c_n\in K$ and $a^Mc_n\in R'$, then $a^Mc_n\in R'\cap K=R$, because $R'$
is integral over $R$ and $R$ is integrally closed.
\end{proof}

\begin{theorem}\label{thm:closed}
Let $P=(1+\theta T)\tau+1$. Then
\[
L(P,U)=\sum_{d\ge0}\frac{T^{\,q+q^2+\dots+q^d-d}}{\prod_{i=1}^d\bigl(1-T^{q^i-1}\bigr)}\,U^d
=\sum_{d\ge0}\frac{(U/T)^d}{\ell_d(-1/T)},\qquad\ell_d(y)=\prod_{i=1}^d\bigl(y-y^{q^i}\bigr).
\]
This series is transcendental over $\F_q(T,U)$. So, in general, $L(P,U)$ is neither rational nor algebraic, and the
question of \cite[\S1A]{GL23} has a negative answer in the strongest sense when $p_{r_0}$ involves $T$.
\end{theorem}

\begin{proof}
Let $\mathfrak p=(\pi)$, $\pi\in A$ monic irreducible of degree $d$ with roots $c,c^q,\dots$ in $\F_{q^d}$. Then
$C_{\mathfrak p}^{[d]}=\prod_{i<d}\bigl(-1/(1+c^{q^i}T)\bigr)$, and with $y=-1/T$,
$\prod_i(1+c^{q^i}T)=T^d\prod_i(c^{q^i}-y)=(-T)^d\pi(y)$, so $C_{\mathfrak p}^{[d]}=1/(T^d\pi(y))$. The map
$a\mapsto1/a(y)$ is completely multiplicative on monic polynomials, so the Euler product is
\[
L(P,U)=\prod_\pi\Bigl(1-\frac{(U/T)^{\deg\pi}}{\pi(y)}\Bigr)^{-1}=\sum_{a\text{ monic}}\frac{(U/T)^{\deg a}}{a(y)}
=\sum_{d\ge0}\frac{(U/T)^d}{\ell_d(y)},
\]
by Carlitz's formula $\sum_{a\text{ monic},\deg a=d}1/a=1/\ell_d$ \cite[Ch.~3]{Go96}. Since $(-1)^{q^i}=-1$ in $\F_q$
for every $q$, $y-y^{q^i}=-1/T+1/T^{q^i}=(1-T^{q^i-1})/T^{q^i}$, which gives the first expression.

Let $c_d\in\F_q(T)$ be the coefficient of $U^d$. Its numerator is a power of $T$ and its denominator is divisible by
$1-T^{q^d-1}$, hence by every monic irreducible polynomial of degree $d$ other than $T$; so every such polynomial is a
pole of $c_d$. If $L(P,U)$ were algebraic over $\F_q(T,U)$, Lemma \ref{lem:eis} with $R=\F_q[T]$ would give $a\ne0$ with
all $c_d\in\F_q[T][1/a]$; taking $d>\deg a$ and an irreducible polynomial of degree $d$ gives a contradiction.
\end{proof}

\begin{remark}
(1) The series of Theorem \ref{thm:closed} is the generating series $\sum_dz^d/\ell_d$ of the coefficients of the
Carlitz logarithm $\log_C(z)=\sum_dz^{q^d}/\ell_d$, at $\theta=-1/T$ and $z=U/T$. In particular the value at $U=T$
converges $T$-adically and is $\sum_d1/\ell_d=\zeta_C(1)$, the Carlitz zeta value, at $\theta=-1/T$. The $T$-adic
valuation of $c_d$ is $q+\dots+q^d-d$, so $L(P,U)$ is a $T$-adically entire function of $U$, in accordance with the
$\pi$-adic theory of Taguchi and Wan \cite{TW96}: in general, meromorphy in $U$ replaces rationality.

(2) Theorems \ref{thm:global} and \ref{thm:closed} give a dichotomy for the question of \cite[\S1A]{GL23}: when
$p_{r_0}$ does not involve $T$ the $\tau$-sheaf has coefficients in $\F_q[T]$ and $L(P,U)$ is rational with a trace
formula; when it does, the coefficients are only in $\F_q[[T]]$ and $L(P,U)$ can be transcendental.

(3) In all the examples with $p_{r_0}$ constant computed by the ancillary program, $L(P,U)$ is even a polynomial in $U$,
as one expects since $X$ is an affine curve.
\end{remark}

\section*{Status}
Lemmas \ref{lem:lang}, \ref{lem:eis}, Theorems \ref{thm:local}, \ref{thm:global}, \ref{thm:closed} and Proposition
\ref{prop:counter} are proved here, Theorem \ref{thm:global} by reduction to the trace formula of B\"ockle--Pink, which
is quoted, and Theorem \ref{thm:closed} using Carlitz's formula, which is quoted; Lemma \ref{lem:eis} is a form of
Eisenstein's theorem on algebraic power series. The novelty of these
statements has not been checked beyond a search of the literature. The ancillary file \texttt{VERIF\_lefschetz.py}
computes $L(P,U)$ up to $U^4$, as power series in $T$ modulo $T^{40}$, by the Euler product over the primes of
$\F_q[\theta]$ of degree $\le4$, for $q=2,3$ (and $q=5$ for Proposition \ref{prop:counter}), and checks Theorem
\ref{thm:global}, Proposition \ref{prop:counter} and the closed formula of Theorem \ref{thm:closed} (up to $U^4$) on
examples. These results have not been checked by anyone else.

\subsection*{Acknowledgements}
The computations and the writing were carried out with the assistance of Claude (Anthropic).


\begin{thebibliography}{Boe12}
\bibitem[BP09]{BP09} G. B\"ockle, R. Pink, \emph{Cohomological Theory of Crystals over Function Fields}, EMS Tracts in
Mathematics 9, European Mathematical Society, 2009.
\bibitem[Boe12]{Boe12} G. B\"ockle, \emph{Cohomological theory of crystals over function fields and applications},
lecture notes, Advanced Courses CRM Barcelona 2010, version of 2012.
\bibitem[Go96]{Go96} D. Goss, \emph{Basic Structures of Function Field Arithmetic}, Springer, 1996.
\bibitem[GL23]{GL23} A. Grishkov, D. Logachev, \emph{Systems of affine equations, their $L$-functions, $t$-holonomic
sequences, non-commutative determinants}, arXiv:2302.13480.
\bibitem[TW96]{TW96} Y. Taguchi, D. Wan, \emph{$L$-functions of $\varphi$-sheaves and Drinfeld modules}, J. Amer. Math.
Soc. 9 (1996), 755--781.
\end{thebibliography}
\end{document}